\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[letterpaper,hmargin=1.06in,top=.84in,bottom=.88in]{geometry}
\usepackage{xcolor}
\definecolor{linkblue}{HTML}{14568C}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{pdftitle={If two unfair dice give equally likely sums, one die must assign at least three different probabilities to its numbers},
 pdfauthor={twinheterodox},pdfsubject={Letac's conjecture for sums of independent integer-valued dice}}
\pdftrailerid{}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\card}[1]{\lvert #1\rvert}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\title{\vspace{-2em}If two unfair dice give equally likely sums, one die must assign\\
at least three different probabilities to its numbers}
\author{twinheterodox\\[-1pt]{\small Prepared with Codex}}
\date{\small December 7, 2026}
\begin{document}
\maketitle
\begin{abstract}
Letac conjectured that if two independent dice with integer labels give every
attainable sum the same probability, then each die must be fair.
We prove the conjecture when each die uses at most two
distinct positive probabilities, however many labels it has.
Additionally, if just one label on the first die has less than maximum probability, we
prove that equally likely sums require the second die to have at least three
distinct probabilities below its maximum. With exactly three, we show that
the probabilities, expressed as fractions of each die's own maximum, form
the set \(\{1,a\}\) on the first die and \(\{1,a,a^2,a^3\}\) on the second,
where \(a\) is the reciprocal of the golden ratio. Whether such dice exist
remains open. We also prove the conjecture when at most two
label pairs give each sum and there are at least as many distinct sums as
differences.
\end{abstract}

\section{Can two probabilities compensate for a repeated sum?}
If every attainable sum of two independent dice with integer labels is
equally likely, must the labels on each die be equally likely too?
Letac conjectured that both dice must be \emph{fair} in this sense.
A die's labels form its finite \emph{support}, the integers it rolls
with positive probability.

The simplest unfair die gives some labels one probability and the rest
another. We allow each die its own choice of at most two probabilities.
The least sum comes from a single pair of labels. Two less likely pairs
giving another sum might together match that single pair's probability.
Could all attainable sums still be equally likely if two different pairs
give the same sum?

\begin{theorem}\label{thm:two}
Let \(X,Y\) be independent dice. If \(X+Y\) is uniform on its support and
each die has at most two distinct positive probability values, both dice
must be fair.
\end{theorem}

Under this two-probability hypothesis, a repeated sum rules out equally
likely totals. Indeed, Theorem~\ref{thm:two} would otherwise force
both dice to be fair. By independence every label pair would then be
equally likely, making a repeated sum at least twice as likely as the
least sum, which comes from just one pair. Thus if either die is unfair,
equally likely sums require at least three distinct probabilities on one die.

Krasner and Ranulac settled the case of a full interval of attainable sums
in 1937~\cite[pp.~397--399]{kr}. Ghidelli dates Letac's question for
arbitrary finite integer supports to around 1969~\cite[\S1]{ghidelli}.
A label is \emph{submaximal} if its probability is below the maximum
on its die. Yu proved fairness for at most five submaximal labels across
both dice~\cite[Theorem~1]{yu-first}. We raised the bound to
seven~\cite[Theorem~1]{seven}, allowing any number at the maximum.
With two distinct probabilities on each die, we also ruled out the case of
four submaximal labels per die~\cite[Proposition~4]{seven}.
Theorem~\ref{thm:two} settles this case for any number of submaximal labels.

To prove Theorem~\ref{thm:two}, we count the pairs at each total according
to which labels carry the lower probability. If the sums were equally
likely for two unfair dice, those counts would violate the Cauchy--Schwarz
inequality for the generating polynomials of the label positions.

Now suppose the first die has one less likely label and all its other
labels are equally likely. How many distinct probabilities must the
second die use if all sums are equally likely?

The first die is unfair and uses exactly two probabilities, so Theorem~\ref{thm:two}
already requires at least three on the second die. We prove that it needs
at least three \emph{below its maximum}, hence at least four in all.

Divide each label's probability by the maximum on its own die and call
this ratio its \emph{weight}.
For example, three labels with probabilities \(2/5,2/5,1/5\) have weights
\(1,1,1/2\). If all sums are equally likely and the second die uses exactly
four distinct probabilities, we show that the weights must form the set
\(\{1,a\}\) on the first die
and \(\{1,a,a^2,a^3\}\) on the second, where \(a=1/\varphi\) and
\(\varphi=(1+\sqrt5)/2\) is the golden ratio. Whether any choice of
integer labels with these weights gives equally likely sums remains open.
In general, the lower bound also depends on the algebraic degree of the
first die's smaller weight.

\begin{theorem}\label{thm:one}
Let \(X,Y\) be independent dice. Suppose \(X+Y\) is uniform on its support and \(X\) has exactly one
submaximal label, of weight \(a\). Let \(W\) denote the set of distinct
submaximal weights of \(Y\). The number \(a\) is algebraic and, writing
\(d=[\Q(a):\Q]\), we have
\[
                 \card{W}\ \ge\ \max\{3,\,2d-2\}.
\]
If \(\card{W}=3\), then \(a=(\sqrt5-1)/2\) and
\(W=\{a,a^2,a^3\}\).
\end{theorem}

Yu proved that even after deleting the two endmost submaximal labels of
the second die, at least two different probabilities must occur among
its remaining submaximal labels~\cite[Theorem~1]{yu}. By our previous result, the three or more
submaximal probabilities required by Theorem~\ref{thm:one} must occur
among at least eight submaximal labels on the second die~\cite[Theorem~2]{seven}.

We next allow arbitrary probabilities on both dice and ask what their
labels alone can tell us. For label sets \(P,Q\), each pair
\((p,q)\in P\times Q\) represents a sum \(p+q\) and a difference \(p-q\).
If two distinct pairs give the same sum \(p+q=p'+q'\), swapping their
second labels gives two representations of one difference,
\(p-q'=p'-q\). Write \(P+Q\) and \(P-Q\) for the sets of distinct sums
and differences.

\begin{theorem}\label{thm:thin}
Let \(P,Q\) be the supports of two independent dice. Suppose all attainable
sums are equally likely, each has at most two representations, and at
least one die is unfair. Then
\[
                         \card{P-Q}>\card{P+Q}.
\]
Each die has at least two distinct submaximal weights. If one has exactly
two such weights, the other has at least four.
\end{theorem}

Under the theorem's hypotheses, the excess \(\card{P-Q}-\card{P+Q}\)
counts exactly the integers that have three representations as a
difference \(p-q\), as we prove in~\eqref{eq:difference}.
Thus if each sum has at most two representations and there are at least
as many distinct sums as differences, equally likely sums force both dice
to be fair. These two conditions can be checked from the integer labels
alone.

\section{Two probability values on each die}\label{sec:two}
\subsection*{The weights at the ends}
Translate the least label on each die to zero. The mass at the least total
is the product of their masses at zero. A more probable label on either
die, paired with the opposite zero label, would exceed that mass. The two
zero labels therefore have maximum weight 1. The same argument from the
other end gives weight 1 at each greatest label. Write \(A_i,B_j\) for the
normalized weights, using zero outside each support. Independence and
uniformity now give the polynomial identity
\[
 A(x)B(x)=H(x),\qquad A(x)=\sum_i A_ix^i,\quad B(x)=\sum_j B_jx^j,
 \quad H_n=[x^n]H\in\{0,1\}.
\]
In particular \(A,B\) are monic factors of a monic integer polynomial.
Their roots are algebraic integers and so are their coefficients, by the
elementary symmetric function formulas. Every weight strictly between
zero and one is thus irrational~\cite[\S4]{yu}. Hare uses the
summands at a fixed total to deduce restrictions on individual entries
in the two factors~\cite[\S2]{hare}. We use Yu's endpoint
observation~\cite[\S4]{yu}.
At the first index \(t\) with a submaximal weight in either factor,
the terms of \(H_t\) other than \(A_t+B_t\) are integers. Positivity
forces both \(A_t,B_t\) to be submaximal and \(A_t+B_t=1\).
In particular one fair die already forces the other to be fair.

\subsection*{Counting pairs with a given total}
Assume for contradiction that both dice in Theorem~\ref{thm:two} are
unfair. For a set of label positions we use the same capital letter for
its indicator polynomial \(\sum_{j}x^j\), with \(j\) running over the set.
Write \(A=U+aF,\ B=V+bG\). Thus \(U,V\) mark weights of 1 and \(F,G\)
mark weights \(a,b\), respectively, with \(a+b=1\). The coefficient of
\(FG\) at a total counts the pairs at that total for which both labels
have submaximal weight.

At \(2t\) exactly one such pair contributes \(ab\). The rest must be
copies of \(a\) or copies of \(b\), since one of each already weighs 1.
One copy alone falls short, since \(ab+a=1-b^2\) and \(ab+b=1-a^2\).
Interchange the dice if necessary to obtain \(ab+\ell b=1\) with an
integer \(\ell\ge2\). The case \(\ell=2\) illustrates why the local
equations look plausible. The weights \(a=(\sqrt5-1)/2,\ b=1-a\)
satisfy both \(a+b=1\) and \(ab+2b=1\).

At any total involving a submaximal weight, let \(k,i,j\) count the
pairs contributing \(ab,a,b\), respectively. Substitution gives
\[
                 1=kab+ia+jb=k+i+(j-i-\ell k)b .
\]
Since \(b\) is irrational, \(k+i=1\) and \(j=i+\ell k\).
Each such total therefore consists either of one \(a\)-pair and one
\(b\)-pair, or of one \(ab\)-pair and \(\ell\) \(b\)-pairs. A remaining
occupied total contains a single unit pair. We have recovered the local
classification of~\cite[\S2.2]{seven}. In polynomial form it says
\begin{equation}\label{eq:local}
 UG=FV+\ell FG,\qquad
 FG,\ FV,\ UV\text{ have coefficients in }\{0,1\}
 \text{ and pairwise disjoint supports}.
\end{equation}

\subsection*{The global contradiction}
Think of \(N=UG\) as the number of \(b\)-pairs at each total. Equation
\eqref{eq:local} says that these counts take just the values 0, 1 and
\(\ell\). To test whether actual positions can realize them, put
\(M=FG\). Regrouping the four indicator polynomials gives
\((UG)(FV)=(FG)(UV)\). By~\eqref{eq:local}, \(FV=N-\ell M\),
so \(N(N-\ell M)=M(UV)\), or \(N^2=M(UV+\ell N)\).
Write \(T=UV+\ell N\). On the unit circle \(N^2=MT\) gives
\(\lvert N\rvert^2=\lvert M\rvert\lvert T\rvert\).
For a polynomial \(L\), let \(\|L\|_2^2=\sum_n |[x^n]L|^2\).
Orthogonality of the powers of \(x\) identifies this with the integral
of \(|L|^2\) over the circle with normalized arc measure. Cauchy--Schwarz
therefore requires
\begin{equation}\label{eq:cs}
                     \|N\|_2^4\le\|M\|_2^2\|T\|_2^2 .
\end{equation}
All three quantities are determined by the local counts. Write
\(u,f,v,g\) for the sizes of \(U,F,V,G\), respectively. By
\eqref{eq:local}, \(M\) has \(fg\) coefficients equal to 1, and \(N\)
has \(fv\) coefficients equal to 1 and \(fg\) equal to \(\ell\).
The \(uv\) unit pairs in \(UV\) occupy other totals. Hence
\[
 \|M\|_2^2=fg,\quad \|N\|_2^2=fv+\ell^2fg,\quad
 \|T\|_2^2=uv+\ell^2fv+\ell^4fg.
\]
Evaluating~\eqref{eq:local} at \(x=1\) gives \(ug=fv+\ell fg\).
Eliminating \(u\) now gives
\[
          \|N\|_2^4-\|M\|_2^2\|T\|_2^2
                         =\ell(\ell-1)f^2vg>0 .
\]
This contradicts~\eqref{eq:cs} and proves Theorem~\ref{thm:two}.

\section{One submaximal label}\label{sec:single}
Assume from now through Section~\ref{sec:three} that the first die has
just one submaximal label, at \(t\), of weight \(a\). The other die
already has weight \(b=1-a\) at \(t\). We first find a second forced
weight, then use the algebraic degree of \(a\) to find more.

\subsection*{Two coefficients at each degree}
Write \(A=U+ax^t\), with \(U\) marking the unit positions. If \(U\)
consists of the two endpoints, Baravelli's trinomial
theorem~\cite[Theorem~1]{baravelli} already forces both factors to
have coefficients in \(\{0,1\}\). Ghidelli earlier proved this for the
three label positions \(0,2,5\)~\cite[Theorem~1.2]{ghidelli}. Hence
\(U\) has an interior position. Reversing both dice about their
respective greatest labels if necessary, we may suppose the first
positive position \(r\) of \(U\) satisfies \(0<r<t\).

The unit at \(r\), paired with zero, fills total \(r\), so \(B_r=0\)
and \(H_r=1\). At \(t+r\), that same unit pairs with \(B_t=b\).
The term \(aB_r\) vanishes, and each unit past \(r\) pairs with an
index below \(t\), where all weights of \(B\) are 0 or 1. A further
unit contribution would overfill this total. The only remaining
contribution is \(B_{t+r}\), so \(B_{t+r}=a\). Thus \(a\) and \(b\)
both occur on the other die. They differ since \(a\ne1/2\).

The same two positions \(jt\) and \(jt+r\), for successive integers
\(j\), distinguish coefficients by their degree in \(a\). In formal
power series at zero,
\begin{equation}\label{eq:degree}
 B=\frac{H}{U+ax^t}
   =\sum_{i\ge0}(-a)^i x^{it}\frac{H}{U^{i+1}} .
\end{equation}
Each series \(H/U^{i+1}\) has integer coefficients since \(U(0)=1\).
In particular every weight of \(B\) lies in \(\Z[a]\). For
\(1\le j<d=[\Q(a):\Q]\), both \(B_{jt}\) and \(B_{jt+r}\) are
polynomials in \(a\) of degree at most \(j\), since \(r<t\). In
the first, the coefficient of \((-a)^j\) is 1. In the second it is
\[
 [x^r]H/U^{j+1}=H_r-(j+1)=-j.
\]
Indeed, \(x^r\) is the first positive power in \(U\), with coefficient
1. The two polynomials have distinct nonzero leading coefficients.
Their values are distinct and irrational by independence of the power
basis \(1,a,\ldots,a^{d-1}\). Values belonging to different \(j\) also
differ. All are necessarily positive submaximal weights of \(B\).
This proves the bound \(2d-2\) in Theorem~\ref{thm:one}. In particular,
if only three submaximal weights occur, \(a\) is quadratic.

There is sometimes room before \(t\) to see \emph{three} distinct
weights at a given degree. Suppose \(2r<t\) and \(d\ge4\). Let \(V_0(x)\)
indicate the unit positions of \(B\) below \(t\). Below degree \(t\)
we have \(H=UV_0\). At \(jt+2r\), the multiplier of \((-a)^j\)
in~\eqref{eq:degree} is therefore
\[
 [x^{2r}]V_0 U^{-j}
    =\binom{j+1}{2}+[x^{2r}]V_0-j[x^{2r}](U-1)V_0 .
\]
Indeed the first term of \(U-1\) is \(x^r\). The two coefficient
extractions on the right are nonnegative integers whose sum is
\([x^{2r}]H\le1\). For \(3\le j<d\) the multiplier is consequently at
least \(\binom j2\ge3\), distinct from \(1\) and \(-j\). Counting this
third weight for each such \(j\) gives \(\card W\ge3d-5\).

\subsection*{A rule for positions}
We will repeatedly use the fact that adding two integer steps in
either order reaches the same position. Move the submaximal label of
the first die to zero, and write \(D\) for the translated positions of
its units. Keep the positions on the other die fixed. The mass at the
translated total \(z\) is
\begin{equation}\label{eq:incoming}
                   a B_z + \sum_{e\in D} B_{z-e}\ \in\ \{0,1\}.
\end{equation}
Call \(z-e\) a predecessor of \(z\) for the step \(e\).
At a position with \(B_z=w>0\), the predecessors must contribute
exactly \(1-aw\). In particular they cannot include a unit.
The steps between submaximal positions also occur in Yu's subset-sum
argument~\cite[\S4]{yu}. Here we need a condition that puts
\emph{every} position of a specified set on a cycle.

\begin{lemma}\label{lem:cycle}
Let \(D,Y\) be finite sets of integers, with \(Y\) nonempty. Suppose
every position with two distinct predecessors in \(Y\) belongs to \(Y\),
and every \(y\in Y\) has a predecessor in \(Y\). Then each \(y\) lies
on a directed cycle of steps in \(D\) staying inside \(Y\).
\end{lemma}
\begin{proof}
Following predecessors backwards from any vertex eventually repeats a
vertex, so every vertex is reachable from a cycle. It suffices to pass
the property of lying on a cycle across an edge \(s\to s+d\) in \(Y\).
Start with a cycle through \(s\) and try to follow its translate by
\(d\), beginning at \(s+d\). For an original step \(z\to z+e\), if
\(e\ne d\), the two positions \(z+d,z+e\) force \(z+d+e\) into \(Y\).
The translated walk can therefore take this step. If the cycle never
uses \(d\), its whole translate closes. At the first step \(e=d\),
the current translated vertex already equals the next original vertex.
Follow the original cycle back to \(s\), then take the edge to \(s+d\).
This gives a positive-length closed walk through \(s+d\), hence a
cycle through it.
\end{proof}

Here is how a unit turns the lemma into a contradiction. Suppose a unit
at \(v\) has a predecessor \(y\in Y\), say \(v=y+e\), where \(Y\)
consists of submaximal positions. The lemma gives a successor \(y+f\)
in \(Y\). Since \(v\notin Y\), \(e\ne f\). The total
\begin{equation}\label{eq:square}
                         v+f=(y+f)+e
\end{equation}
receives the whole unit from \(v\) and a positive contribution from
\(y+f\), contrary to~\eqref{eq:incoming}.

\begin{lemma}\label{lem:twofill}
If at one position of weight \(a\) and one position of weight \(b\)
all predecessors of positive weight have weight \(a\) or \(b\), then
\(a^2=b\), so \(a=(\sqrt5-1)/2\).
\end{lemma}
\begin{proof}
The required predecessor sums \(1-a^2\) and \(1-ab\) are each below
one, so neither can use both \(a\) and \(b\). At the first position
only \(b\)'s would require \(1+a\) copies. Thus \(a^2+ka=1\) for an
integer \(k\ge1\). At the second position only \(a\)'s would give
\(ab+k'a=1\), and eliminating \(a^2\) would make
\((1+k+k')a=2\). Thus \(ab+\ell b=1\). Adding the two predecessor
sums gives \(ka+\ell b=a+2b\). The numbers \(a,b=1-a\) are linearly
independent over \(\Q\), so \(k=1\) and \(\ell=2\).
\end{proof}

If the set \(W\) of submaximal weights is just \(\{a,b\}\), this lemma
applies. A position of weight \(b\) then receives exactly two incoming
\(b\)'s, a position of weight \(a\) receives one \(a\), and a unit
receives one \(b\). Outside the support of \(B\), a total filled by
submaximal predecessors can use only one \(a\) and one \(b\), by rational
independence. Thus two incoming \(b\)'s force a position of weight \(b\),
and all such positions have a predecessor of that weight. Applying
Lemma~\ref{lem:cycle} to these positions gives the impossible
total~\eqref{eq:square} at a unit. This proves \(\card{W}\ge3\).

\subsection*{How small must a probability be?}
The same argument controls the smallest positive weight even when
there are many distinct weights.
\begin{proposition}\label{prop:minimum}
With one submaximal label of weight \(a\) on the first die, the least
weight \(m>0\) on the other satisfies
\[
                          m<\frac1{2+a},\qquad m<\sqrt2-1 .
\]
\end{proposition}
\begin{proof}
Put \(f(w)=1-aw\). If \((2+a)m>1\), every positive position requires
\(0<f(w)<2m\) from its predecessors. It must receive a single weight
\(f(w)\). The finite set of weights would therefore contain the whole
orbit of \(1\) under \(f\). This orbit is infinite, since at each
iteration its nonzero distance to the fixed point \(1/(1+a)\) is
multiplied by \(a<1\).

In the equality case the same argument applies until the orbit reaches
\(m\). The weight \(2m=f(m)\) cannot be available, or the entire
finite set would again be closed under \(f\). Hence each position of
weight \(m\) receives two weights \(m\). Conversely, two incoming
weights \(m\) force an \(m\)-position. Indeed \(m=1/(2+a)>1/3\), so a
total outside the support cannot reach 1 from \(2m\) because any further
weight exceeds the gap. Other positive positions require less than
\(2m\). By Lemma~\ref{lem:cycle}, each \(m\)-position has an internal
successor. Trace unique predecessors from a unit until the first
\(m\)-position \(y\). Its successor along this trace has weight
\(w=(1-m)/a>1-m\), while its internal successor has weight \(m\).
Interchanging the two steps as in~\eqref{eq:square} produces a total
of weight at least \(w+m>1\). This also excludes equality. Finally
\(m\le a\) because \(a\) occurs on the other die, so \(m(2+m)<1\).
\end{proof}

\section{Why three submaximal weights force powers of the golden ratio}\label{sec:three}
Suppose the exceptional label on the first die has weight \(a\) and
the second die has exactly three distinct submaximal weights. We already
know that two of them are \(a\) and \(b=1-a\). Call the third \(c\).
We first determine \(a\). A position of weight \(a\) and one of weight
\(b\) on the second die impose two equations on their predecessors.
Those equations, together with the cycle obstruction of
Section~\ref{sec:single}, force \(a^2=b\), so \(a=1/\varphi\).
We then determine \(c\). With \(a\) fixed, the question is where two
incoming weights \(b\) can occur without forcing the contradiction
at a unit in~\eqref{eq:square}.

\subsection*{Determining the exceptional weight \(a\)}
Section~\ref{sec:single} shows that \(a\) is quadratic, and
\eqref{eq:degree} gives \(c\in\Z[a]\).
Since \(a\) is an algebraic integer and \(a+b=1\), we can write
\[
                           c=m a+n b,\qquad m,n\in\Z .
\]
Choose a position of weight \(a\) and a position of weight \(b\).
Their combined predecessor mass is \((1-a^2)+(1-ab)=a+2b\).
If together they use \(I,J,K\) copies of \(a,b,c\), respectively,
independence of \(a,b\) over \(\Q\) gives
\begin{equation}\label{eq:coordinates}
                         I+Km=1,\qquad J+Kn=2 .
\end{equation}
If \(K=0\), neither chosen position receives a \(c\), so
Lemma~\ref{lem:twofill} gives \(a=\varphi^{-1}\) directly. This
determines \(a\) while leaving \(c\) to be found. Suppose \(K>0\).
We use~\eqref{eq:coordinates} to restrict \(c\) and test the
remaining possibilities at other positions.

\paragraph{Suppose \(a<1/2\).}
Here \(b>a\). In~\eqref{eq:coordinates}, \(m\le1\). If \(m=1\), the
conditions \(c<1\) and \(c\ne a\) require \(n\le-1\), which gives \(c<0\).
Hence \(m\le0\), and \(c>0\) forces \(n=1\) or 2. Also \(m=0\) would
give \(c=b\) or \(c=2b>1\). Write \(c=n-La\) with \(L=n-m\ge2\).
All three weights have nonnegative constant coordinate in the basis
\(1,a\). Write \(a^2=T a-N\), where \(T,N\) are its integer trace
and norm. The required sums \(1-a^2,1-ac\) have constant coordinates
\(1+N,1-LN\). Both must be nonnegative. Since \(N\) is a nonzero
integer, \(N=-1\). The predecessors at an \(a\)-position thus have
constant coordinate zero, so they consist entirely of \(a\)'s.
Consequently
\[
                     a^2+u a=1,\qquad u\in\Z,\quad u\ge2 .
\]

We next show that \(c=a^2\). The coordinates of \(1-ac\) are
\((1+L,-n-uL)\). Among weights with positive constant coordinate,
the most negative ratio of linear to constant coordinate is \(-L/n\),
attained by \(c\). Copies of \(a\) can only increase the linear
coordinate. Thus \(n+uL\le (1+L)L/n\). Also \(c>0\) gives
\(L<n/a=n(u+a)<nu+1\). Together these say
\[
                    n^2\le L(L+1-nu),\qquad L\le nu.
\]
They force \(L=nu\), and hence \(c=n a^2\). For \(n=2\), let \(i,j,k\)
count the incoming \(a,b,c\) at a \(c\)-position. The two coordinates
give \(j+2k=2u+1\) and \(i-j-2uk=-2-2u^2\). The first gives \(k\le u\),
but then the second gives \(i=-1+(2u-2)(k-u)<0\). We are left with
\(c=a^2\).

Let \(Y_0\) be the labels of weight \(b\) or \(c\). Each contributes
constant coordinate 1 in the basis \(1,a\). The weight \(a\) contributes
zero. Thus at a position of weight \(1,a,b,c\), the number of predecessors
in \(Y_0\) is the constant coordinate of \(1-aw\) for the corresponding
weight \(w\), respectively \(1,0,2,u+1\). Outside the support there is
at most one such predecessor, by taking the constant coordinate of the
total mass. Two predecessors in \(Y_0\) therefore force membership in
\(Y_0\), and every position in \(Y_0\) has a predecessor there.
Every unit also has one. Lemma~\ref{lem:cycle} and~\eqref{eq:square}
give the contradiction. This excludes \(a<1/2\).

\paragraph{Suppose \(a>1/2\).}
First consider \(m\le0\). Positivity and~\eqref{eq:coordinates} allow
only \(n=1,2\). With \(n=1\) one gets \(b\) or a nonpositive weight.
With \(n=2\) any \(m\le-2\) is impossible, leaving \(c=2b\) or \(c=2b-a\).
If \(c=2b\), replacing each \(c\) in the two chosen predecessor sums
by two \(b\)'s gives the two numerical fillings of
Lemma~\ref{lem:twofill}, hence \(a=\varphi^{-1}\). For \(c=2b-a>0\) we have
\(a<2/3\) and \(K=1\) by~\eqref{eq:coordinates}. One selected position
uses only \(a,b\), and its total predecessor mass is less than 1, so it
uses only one of them. At an \(a\)-position, copies of \(b\) would require
\(1+a\) copies, while \(0<(1-a^2)/a<3/2\) forces precisely one \(a\).
At a \(b\)-position, \(1<(1-ab)/a<2\) rules out copies of \(a\),
while \(1<(1-ab)/b<3\) forces two \(b\)'s. Either possible equality
gives \(a^2=1-a\).

The remaining choice is \(m=1\). Write \(c=1-Lb\) with \(L\ge2\).
In the basis \(1,b\) all available weights have nonnegative constant
coordinate. If \(N_b\) is the norm of \(b\), the constant coordinates
of \(1-a^2,1-ab\) are \(N_b,1-N_b\), respectively, so \(N_b=1\).
There is an integer \(\ell\ge2\) such that
\[
                b^2=(\ell+1)b-1,\qquad \ell+1=b+1/b.
\]
For \(\ell=2\) this gives \(a=1-b=\varphi^{-1}\). Suppose \(\ell\ge3\).
A \(b\)-position requires \(\ell b\), with zero constant coordinate,
so takes \(\ell\) copies of \(b\). An \(a\)-position requires
\(1-(\ell-1)b<a\). Its constant coordinate forces one \(c\), giving
\(L\ge\ell-1\). Since \(L<1/b=\ell+1-b\), either \(L=\ell-1\)
or \(L=\ell\).

At a \(c\)-position write \(1-ac=ia+jb+kc\). Its two coordinates give
\[
            i+k=L,\qquad j=1+L(1-\ell)+(L-1)k .
\]
If \(L=\ell-1\), even \(k=L\) gives \(j=1-L<0\). If \(L=\ell\), only
\(k=\ell,\ i=0,\ j=1\) works, so \(c=ab\). Comparing the same two
coordinates at all positions gives the following possible predecessor
lists. We write, for example, \(\ell[c]+[b]\) for \(\ell\) incoming
weights \(c\) and one \(b\).
\[
\begin{array}{c|ccccc}
 B_z &1&a&b&c&0\text{ (occupied total)}\\ \hline
 \text{predecessors}&[b]&[c]+[b]&\ell[b]&\ell[c]+[b]&
       [1]\ \text{or }[a]+[b]\ \text{or }[c]+\ell[b]
\end{array}
\]
Two incoming \(c\)'s thus force a \(c\)-position, and each \(c\)-position
has a \(c\)-predecessor. Choose the \(c\)-predecessor of an \(a\)-position.
By Lemma~\ref{lem:cycle} it also has a \(c\)-successor. The two steps
lead to a common total receiving both an \(a\) and a \(c\), which occurs
in none of the lists. This excludes \(\ell\ge3\).

The rational value \(a=1/2\) is impossible. We have proved that in
every case \(a=(\sqrt5-1)/2\). We must still determine \(c\).

\subsection*{Determining the third weight}
Now \(b=a^2\) and \(ab+2b=1\), so a \(b\)-position needs incoming
mass \(2b\). Suppose every \(b\)-position receives two \(b\)'s
and no other position can receive two. Lemma~\ref{lem:cycle} then
puts each \(b\)-position on a cycle. As we show below, every unit
has a \(b\)-predecessor. The unit and that predecessor's successor on
the cycle would contribute to the same total as in~\eqref{eq:square},
exceeding 1.
The third weight \(c\) must therefore let a \(b\)-position receive
something else or let two \(b\)'s enter another position.
Checking these two possibilities will leave four candidates,
\(2b,a^3,a^4,a^5\). Only \(a^3\) and \(a^4\) need the table below.

To check the possible fillings, note that \(a(1+a)=1\), so
\(a\) and all its powers are units of the ring \(\Z[a]\).
If \(kc\) is a power of \(a\) for a positive integer \(k\), division
by this unit shows that \(1/k\) is a rational algebraic integer, so
\(k=1\). Likewise \(kc=2b\) implies \(k\mid2\).
Since \(3b>1\), at most two \(b\)'s can enter any total.

\begin{itemize}
\item A unit requires predecessor mass \(b<a\). Filling it entirely
with \(c\)'s would give \(kc=b\), impossible for \(c\ne b\).
Exactly one \(b\) enters every unit. An \(a\)-position requires
mass \(a<2b\).
\item A \(b\)-position requires \(2b\). One incoming \(b\) cannot
have its remaining gap \(b\) filled with copies of \(c\). With no
incoming \(b\) there is at most one \(a\). If it occurs, the gap is
\(2b-a=a^4\), forcing \(c=a^4\). Otherwise \(kc=2b\) forces \(c=2b\).
\item Outside the support, two incoming \(b\)'s leave \(1-2b=a^3\),
less than both \(a\) and \(b\), so \(c=a^3\).
\item At a \(c\)-position two incoming \(b\)'s leave
\(1-ac-2b=a(b-c)<b\). Any remaining mass must come from copies of
\(c\). Hence \((a+k)c=a^3\), with \(k\ge1\) since \(c\ne b\).
The algebraic integer \(a+k\) divides a unit, so its norm
\(k^2-k-1\) equals \(1\) or \(-1\). This gives \(k=1,2\) and
\(c=a^4,a^5\), respectively.
\end{itemize}
This gives the four candidates. For \(c=2b\), its own
position requires \(1-2ab\), which lies strictly between \(b\) and
\(\min(a,2b)\). No filling is possible. For \(c=a^5=2a-3b\), consider
the rationally independent coordinates \(a,b\). At a unit, at an
\(a\)- or \(b\)-position, and outside the support, the required
predecessor sums are \(b,a,2b,a+b\), respectively (an outside total
can also be empty). Their \(a\)-coordinate is at most one. An incoming
\(c\) would contribute two to that coordinate, and all other possible
inputs have nonnegative \(a\)-coordinate. Thus every translate of a
\(c\)-position by every step in \(D\) would again be a \(c\)-position,
which is impossible for a nonempty finite set and a nonzero step.

This leaves \(c=a^3\) and \(c=a^4\). For each candidate, equating
coordinates in the basis \(a,b\) gives every filling in the table.
The rows that accept an incoming \(c\) tell us which weights can
follow a \(c\)-position. We use those rows to exclude \(c=a^4\).

\noindent\begin{minipage}{\linewidth}
In the \(c=a^3\) column, a total outside the support can receive
\(2b+c=1\). In the \(c=a^4\) column, a \(b\)-position can receive
\(a+c\) in place of two \(b\)'s because \(c=a^4=2b-a\).
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
\(B_z\) & Incoming weights for \(c=a^3=a-b\) &
            Incoming weights for \(c=a^4=2b-a\)\\
\midrule
\(1\) & \(b\) & \(b\)\\
\(a\) & \(a\) or \(b+c\) & \(a\)\\
\(b\) & \(2b\) & \(2b\) or \(a+c\)\\
\(c\) & \(a+c\) or \(b+2c\) & \(2b+c\) or \(a+2c\)\\
\(0\), occupied & \(1,\ a+b\) or \(2b+c\) & \(1\) or \(a+b\)\\
\bottomrule
\end{tabular}
\end{center}
\end{minipage}

For \(c=a^4\), start at any \(c\)-position \(z\). Every successor has
weight \(b\) or \(c\), since only these rows can take an incoming \(c\).
Pick three distinct steps \(e_1,e_2,e_3\) in \(D\), available by the
trinomial theorem. At \(z+e_i+e_j\), two inputs from \(\{b,c\}\)
force weight \(b\) or \(c\) there. If it is \(b\), both inputs must
be \(b\). At \(z+e_1+e_2+e_3\) the three pairwise sums give three
distinct predecessors. The table allows only \(2b+c\). Two of those
pairwise sums therefore have weight \(b\), forcing all three original
successors \(z+e_i\) to have weight \(b\). Since any three steps
could be chosen, every successor of every \(c\)-position has weight
\(b\). But every \(c\)-position requires an incoming \(c\).
This contradiction leaves only \(c=a^3\), completing the proof of
Theorem~\ref{thm:one}.

The table also gives a restriction on any placement of the remaining
weights. Every \(b\)-position needs two distinct \(b\)-predecessors.
At the least such position both steps must be negative, and at the
greatest both must be positive. The first die must therefore have at
least two unit labels on each side of its exceptional label. The
\(a^3\)-positions also have to lie on cycles. Each has an incoming
\(a^3\), and two incoming \(a^3\)'s force an \(a^3\)-position, so
Lemma~\ref{lem:cycle} applies. Whether there is any finite placement
satisfying all the rows remains open.

\section{When at most two pairs give each sum}\label{sec:thin}
We return to arbitrary weights on both dice. Throughout this section
assume a uniform sum, at least one unfair die, and at most two
representations of any sum. Let \(P,Q\) be the supports. The weight of
each pair that falls short of 1 now determines the weight of its
partner exactly. Switching the second labels of the partners turns a
collision of sums into a coincidence of differences.

\subsection*{Why a triple difference must occur}
Take distinct pairs \((p_i,q_i)\), \(1\le i\le h\), with a common
difference \(p_i-q_i\), and put \(x_i=A_{p_i},\ y_i=B_{q_i}\).
For \(i\ne j\) the two representations of \(p_i+q_j=p_j+q_i\)
exhaust its probability, so
\begin{equation}\label{eq:cross}
                       x_i y_j+x_j y_i=1 .
\end{equation}
No product of two weights equals \(1/2\), since the product is an
algebraic integer. The matrix with entries \(1-x_i y_j-x_j y_i\)
is consequently diagonal with nonzero diagonal. Yet it is a sum of
three matrices of rank at most one. Its rank is \(h\), giving
\(h\le3\).

We also need a difference that really occurs three times. Let \(f\)
be the first submaximal label of the first die. For each \(j\in Q\),
the pair \((f,j)\) has weight less than one and hence a unique partner
\((p,h)\) with \(f+j=p+h\). Count those partners by their second
label \(h\). The greatest label of \(Q\) is never used. If it were,
then \(j<h\) would give \(p<f\), so both labels of \((p,h)\) would
have weight 1. That pair alone would fill the total. Hence some other
\(h\) occurs at least twice. For its two distinct partners we have
\[
                       f-h=p_1-j_1=p_2-j_2 .
\]
We call three pairs at one difference a \emph{difference triple}. This
one includes a pair whose first weight is \(A_f\). Interchanging the dice gives a triple containing
the first submaximal weight of the second die as well.

Write \(r_+(n),r_-(n)\) for the numbers of representations by a sum
and a difference. Swapping the two second labels gives a bijection
between unordered pairs of representations of the same sum and of
the same difference. Thus \(\sum_n\binom{r_+(n)}2=\sum_n\binom{r_-(n)}2\).
On the sum side each double representation reduces the number of
distinct totals by one from \(\card P\card Q\). A triple difference
counts three collisions in the binomial sum but reduces the number
of distinct differences by only two. Since no difference occurs four
times, it follows that
\begin{equation}\label{eq:difference}
          \card{P-Q}-\card{P+Q}=\#\{h:r_-(h)=3\}>0 .
\end{equation}
This proves the assertion about support sizes in Theorem~\ref{thm:thin}.
If either support is symmetric, the two cardinalities agree. Fairness
for a symmetric support is known even without the restriction on
representations~\cite[Theorem~3]{hasan}.

\subsection*{How many different weights a triple needs}
In a difference triple all three \(x_i\) are distinct. Indeed,
\(x_1=x_2\) in the two equations with index 3 would give \(y_1=y_2\),
and then \(x_1y_1=1/2\). The \(y_i\) are likewise distinct. The
triple cannot contain a unit weight on both sides. If \(x_i=y_j=1\)
for \(i\ne j\), the cross sum already exceeds 1. If \(x_i=y_i=1\),
then \(x_j+y_j=x_k+y_k=1\) for the other two indices, and their cross
sum falls short of 1 by \(x_jx_k+y_jy_k>0\). Thus at least two
distinct submaximal weights occur on each side and at least three
on one side.

It remains to rule out exactly two submaximal values on one die
against exactly three on the other. We can determine both weights
on the first die from a single parameter even when the second uses
arbitrarily many values.

\begin{samepage}
\begin{proposition}\label{prop:thinweights}
Under the hypotheses of Theorem~\ref{thm:thin}, suppose the first die
has exactly two submaximal values \(a,c\), with \(a\) at its first
submaximal label. Its last submaximal label also has weight \(a\),
and \(a>1/2\). Put \(b=1-a,\ E=a^2+b^2\). Then \(c=b/E\).
On the second die the least weight is \(b\), the weights \(1-ab\)
and \(1-cb\) occur, and every weight other than \(b\) is at least
\(1-\min(a,c)\).
\end{proposition}
\end{samepage}
\begin{proof}
At the first submaximal position the second die has weight \(b\).
Use the difference triple that contains \(b\). Its first-die weights
must be \(1,a,c\), and all three opposite weights must be submaximal.
Solving~\eqref{eq:cross}
gives, for \(\{i,j,k\}=\{1,2,3\}\),
\[
            y_i=\frac{x_j+x_k-x_i}{2x_j x_k}.
\]
Hence the three opposite values paired respectively with \(1,a,c\)
are
\[
             s=\frac{a+c-1}{2ac},\qquad
             v=\frac{1+c-a}{2c},\qquad
             w=\frac{1+a-c}{2a}.
\]
Every difference triple uses these same lists, since the three weights
on the first side must be distinct. One of \(s,v,w\) equals \(b\).
It cannot be \(v\), since \(2bc=b+c\)
would give \(b(1-c)+c(1-b)=0\).

First bound the weight \(z\) at any submaximal second-die label \(q\)
outside the three listed values. For each \(p\in P\), the pair
\((p,q)\) has one partner \((p',q')\) at the same sum. The map
\(p\mapsto p'\) is injective. Two different \(p_i\) with the same
image would give the difference triple
\(p'-q=p_1-q'_1=p_2-q'_2\), which would include the weight \(z\).
Thus the map is a permutation of \(P\). Take an image \(p'\) of weight
\(m=\min(a,c)\). The two partners give \(1=A_p z+m B_{q'}\le z+m\).
It follows that every such \(z\) is at least \(1-m\).

If \(b=w\), then \(c=b+2a^2<1\), so \(a<1/2\) and \(m=a\).
The triple contains \(s=a/c,\ b,\ v=(1-ab)/c>b\).
Here \(a<s<1/2<b\), with \(s<1/2\) following from \(a+c-1<ac\).
Every other weight is at least \(1-a=b\). In particular \(s\) is
the least weight on the second die and the only one below \(b\).
Now pair \(c\) with a unit. Its partner must have weight \(1-c<a\).
On the first die neither 1 nor \(c\) can occur in that partner,
since \(s>a\) and \(cs=a\). So the first weight is \(a\), and the
second must be \((1-c)/a=1-2a<b\), hence equals \(s=a/c\).
Substitution into \(c(1-2a)=a\) gives \(1/4=a(1-a+a^2)\),
impossible for an algebraic integer \(a\).

We are left with \(b=s\). Substitution gives
\[
           c=b/E,\qquad v=1-ab,\qquad w=a^2/E=1-cb .
\]
Since \(c<1\), this forces \(a>1/2\). Both \(v,w\) exceed \(1/2\).
Reflect both supports by \(p\mapsto\max P-p,\ q\mapsto\max Q-q\).
This preserves all pair weights and makes the last submaximal label
the first. Its weight is therefore \(1-b=a\), since \(b\) is the only
triple weight below \(1/2\).
Finally \(b\le 1-m\), and \(b\le c,\ b<a\) show that \(ab,cb\le m\).
The bound for all remaining weights follows.
\end{proof}

\subsection*{Why two submaximal weights on one die require at least four on the other}
Suppose the first die has two distinct submaximal weights \(a,c\) and
the second has exactly three. By Proposition~\ref{prop:thinweights}
the weight sets are \(\{1,a,c\}\) and \(\{1,b,H,J\}\), where
\[
 b=1-a<\tfrac12,\qquad E=a^2+b^2,\qquad c=b/E,\qquad
 H=1-ab,\qquad J=1-cb=a^2/E .
\]
Every product \(z<1\) needs a partner of weight \(1-z\). A pair
contributing \(z\) leaves its sum short of 1, and at most one more
pair can contribute. No product equals \(1/2\), since each is an
algebraic integer.

Of the twelve products, set aside \(1\cdot1\). Four pairs already
give the required total,
\[
     a+b=1,\qquad ab+H=1,\qquad cb+J=1,\qquad aJ+cH=1.
\]
The last equality follows from \(aJ+cH=a+c(1-2ab)=a+cE=a+b=1\).
These eight entries form a set \(S\) closed under \(z\mapsto1-z\),
even if some values coincide. Three entries remain, \(u=aH,\ c,\ v=cJ\).

First we show that only \(c\) can partner \(v\). To put \(v\) outside
\(S\), observe that \(b<v<a\). Indeed,
\[
 \frac{v}{b}=\left(\frac aE\right)^2>1
       \quad\text{since }a-E=b(a-b)>0,\qquad
 \frac{v}{a}=\frac{ab}{E^2}<1
       \quad\text{since }ab<\tfrac14,\ E>\tfrac12 .
\]
Thus \(ab,cb,b\) lie below \(v\), while \(a,H,J\) lie above it
since \(H-a=b^2\) and \(v=cJ<J\). Equality with \(aJ\) would give
\(c=a\), and equality with \(cH\) would give \(J=H\), again forcing
\(c=a\). Hence \(v\notin S\), so \(1-v\notin S\). Moreover
\[
                u+v-1=(a-c)(H-J)=-b(a-c)^2<0 .
\]
This rules out \(u\) as the partner of \(v\), and \(v\ne1/2\) rules
out \(v\) itself. It follows that \(c+v=1\).

Now \(u\) needs a partner of its own. Subtracting \(aJ+cH=1\) from
\(c+cJ=1\) gives \((a-c)J=c(1-H)>0\). Hence \(a>c\) and
\(J-H=b(a-c)>0\). We have \(u<c\) because \(u+v<1=c+v\), and
\(u-v=(a-c)(1-b(a+c))>0\) because \(b<1/2\) and \(a+c<2\).
Thus \(v<u<c\). Of the eight entries in \(S\), \(ab,cb,b\) lie
below \(v\) and \(a,H,J\) above \(c\). The last two satisfy
\(cH<cJ=v\) and \(aJ>aH=u\). Hence \(u,1-u\notin S\).
Since \(c\) and \(v\) are each other's complements and \(v<u<c\),
only \(u\) itself can partner \(u\). This forces the impossible
product \(u=1/2\), completing the proof of Theorem~\ref{thm:thin}.

\section*{Verification and the open case}
Two collaborating Codex agents independently checked Theorem~\ref{thm:two}
in the research notes, and each reviewed one of the other two proofs
in draft. A subsequent audit of the December 7 draft checked all three
proofs, taking Baravelli's trinomial theorem as an input, and supplied
the complementary-pair argument above.
From the paper directory, \texttt{python3 checks/verify.py} reproduces
the Cauchy--Schwarz discrepancy in Section~\ref{sec:two}, both columns
of the golden-ratio table in Section~\ref{sec:three}, and the product
identities in Section~\ref{sec:thin}. It also checks the last exclusion
by a separate polynomial gcd calculation.

For Theorem~\ref{thm:one}, it remains open whether any two dice with
relative weights \(\{1,a\}\) and \(\{1,a,a^2,a^3\}\), with a single
submaximal label on the first die and \(a=1/\varphi\), can give equally
likely sums.

\end{document}